\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,inner=29mm,outer=29mm,top=27mm,bottom=27mm,headheight=22pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{link}{HTML}{005A64}
\definecolor{soft}{HTML}{425769}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Trace congruences for split hyperelliptic curves},pdfauthor={Martin Belton}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{soft}\leaders\hrule height .25pt\hfill}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\bit}{\epsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\D}{\mathcal D}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{soft} PREPRINT \quad$\cdot$\quad 2 JANUARY 2027}\par
\vspace{13pt}
{\LARGE\bfseries Trace congruences for split hyperelliptic curves\par}
\vspace{10pt}{\large Martin Belton\par}
\end{center}

\begin{abstract}
For a split hyperelliptic curve of genus $g\ge 2$ over an odd finite field, we give its Frobenius trace modulo 32 in terms of the sum of elliptic traces on four-element branch subsets, one bit computed at the branches, and the twist. For $1\le r\le g$ we give explicit symmetric weights for the traces on even subsets of size at most $2r$ for the analogous congruence modulo $2^{2r+1}$. For a monic model with $n$ finite roots, exact labelled quadratic residue counts through $s$ roots determine the trace modulo $2^{s+1}$ for $2\le s<n$. In genus three this precision is sharp for $s=3,4,5$. In every genus above one, triples fail to determine the trace modulo 32 over infinitely many fields of characteristic five. The failures at $s=3,4$ persist in every odd-degree extension, whereas equality of the input can break down at $s=5$. A common permutation of the labels induced by affine reflections gives an extra digit, as does one induced by split projective involutions at even levels $s\ge4$.
\end{abstract}

\section{Introduction}

Take seven distinct elements of an odd finite field and adjoin the point at infinity. The double cover branched there has genus three. Each of the 70 four-element subsets gives an elliptic curve after a choice of origin and twist. How much of the genus-three trace can one read from the elliptic traces? For a fixed field and twist, their sum and a single correction bit suffice modulo 32 if the equations use consistent linear forms. Over $\F_{233}$ one can move a single root while keeping all labelled triple counts unchanged. Exactly one of the 70 elliptic traces changes modulo 32. Its change accounts for the change in the genus-three trace.

The forward counting problem is classical. For pattern estimates see \cite[Theorem~2.1]{Conrad}, and for exact counts of triples and quadruples in finite fields see \cite{Cohen}. Expanding the indicators that $x-a,x-b,x-c$ are nonzero squares gives the character sum for $y^2=(x-a)(x-b)(x-c)$, lower moments and corrections at the roots. Kiritchenko, Tsfasman, Vl\u{a}du\c{t} and Zakharevich \cite[Theorem~2.3]{KTVZ} decompose the Jacobian of a cover associated with consecutive residues. Buchaev and Tsfasman \cite[(25)--(32)]{BT} expand word counts in subset traces, treating lengths four and five in detail. Our inverse question concerns the precision obtainable from small subsets of arbitrary labelled roots.

Throughout the paper $q$ is odd, $\chi$ is the quadratic character of $\F_q$ extended by $\chi(0)=0$, and curves are understood to be smooth and projective. Write
\[
 a(C)=q+1-\#C(\F_q).
\]
We work in genus $g\ge1$. A split model has $2g+2$ distinct rational branch points on $\PP^1$. We first give a projective formula for such models. In affine coordinates we also study a second, more detailed input. For a labelled tuple $A=(a_1,\ldots,a_n)$ of distinct field elements, let
\begin{equation}\label{tables}
 N_I(\sigma)=\#\{x\in\F_q:\ \chi(x-a_i)=\sigma_i\text{ for all }i\in I\},
 \qquad \sigma\in\{-1,0,1\}^{I}.
\end{equation}
Let $\D_s(A)$ consist of $q,n$ and these integer counts for $1\le |I|\le s$. The observer knows the labels but has no access to the coordinates. This distinction makes the negative results applicable to arbitrary functions of the tables. We take the monic model $C_A$ given by $y^2=\prod_i(x-a_i)$ for this question. A known twist simply multiplies the trace by its quadratic character.

When $q\equiv1\pmod4$, the cells in \eqref{tables} are generalized intersection numbers in the Paley graph. Distances $0,1,2$ correspond respectively to $0,+1,-1$. Brouwer and Martin \cite[preprint, pp.~1--2]{BM} express triple intersections in terms of a cubic sum and exhibit paths over $\F_{13}$ with different common-neighbour counts. After matching the path labels their formula already gives equal $\D_2$ and traces differing by eight.

There are two further useful comparisons. Costa et al.\ \cite[Proposition~2.4]{Costa} use the permutation of the branches to determine a Weil polynomial modulo two. In our split setting this permutation is trivial. Binary weights also encode point counts of split curves \cite[Proposition~2]{Joyner}. Weight polarization \cite[\S2.2]{Ward} explains the basic powers of two in the inverse problem. We make the coefficients and the single branch correction explicit, then test the precision against exact equality of the smaller tables.

\section{A projective congruence in every genus}\label{sec:projective}

Fix $g\ge1$, put $m=g+1$, and let $B\subset\PP^1(\F_q)$ have size $2m$. For each $b\in B$ choose a nonzero $\F_q$-linear form $\ell_b$ vanishing at $b$, and take $c\in\F_q^\times$. Consider
\[
 C:\quad Y^2=c\prod_{b\in B}\ell_b(X,Z),
\]
where $Y$ has weight $m$. For $\varnothing\ne J\subseteq B$ of even size, let $a_J$ be the trace of the double cover defined by $\prod_{b\in J}\ell_b$ with coefficient one. Write
\[
 A_j=\sum_{\substack{J\subseteq B\\ |J|=2j}}a_J .
\]
By Riemann--Hurwitz, a $2j$-branch cover has genus $j-1$. Two-branch covers have trace zero. A four-branch cover has genus one and a rational ramification point, so it becomes an elliptic curve on choosing such a point as origin.

For a vector $v_b$ representing $b$ define
\begin{equation}\label{bit}
 s_b=\sum_{d\in B\setminus\{b\}}\chi(\ell_d(v_b)),\qquad
 k_b=\frac{\abs{s_b}-1}{2},\qquad
 \bit_r=\sum_{b\in B}\binom{k_b+r}{2r}\pmod 2 .
\end{equation}
The integer $s_b$ is odd and its absolute value is independent of the representative. The bit uses the chosen forms and is represented by $0$ or $1$. We use $\binom uv=0$ for integers $0\le u<v$.

\begin{theorem}\label{general}
For $1\le r\le g$,
\begin{equation}\label{master}
 a(C)\equiv \chi(c)(-1)^{m+r}
 \left(\sum_{j=2}^r\binom{g-j}{r-j}A_j
 -\binom gr(q+1)+4^r\bit_r\right)\pmod{2^{2r+1}} .
\end{equation}
In particular, for $g\ge2$ one has
\begin{equation}\label{elliptic}
 \boxed{\displaystyle
 a(C)\equiv\chi(c)(-1)^{g+1}
 \left(\sum_{|J|=4}a_J-\binom g2(q+1)+16\bit_2\right)\pmod{32}.}
\end{equation}
\end{theorem}

In the standard affine convention take $\ell_b=X-bZ$ for finite $b$ and $\ell_\infty=Z$ when infinity is a branch. A set of four containing infinity gives a cubic, and a set of four finite branches gives a quartic. For the latter, the two rational points above infinity contribute the extra $-1$ to $a_J=-1-\sum_{x\in\F_q}\chi(\prod_{b\in J}(x-b))$. All auxiliary twists are fixed by the chosen forms. Rescaling an individual form may change several auxiliary traces. The coefficient $c$ must then compensate for this scaling if one wants to keep the original cover.

\subsection{Proof of Theorem~\ref{general}}

At $x\in\PP^1(\F_q)$ choose a nonzero representative $v_x$ and set $h_b=\chi(\ell_b(v_x))$. Write $e_j$ for the elementary symmetric functions of these entries, with $e_0=1$. Changing the representative preserves the row or reverses all its signs simultaneously. Define
\begin{equation}\label{B}
 B_r=[u^{2r}](1-u^2)^{r-m}\prod_{b\in B}(1+u h_b)
     =\sum_{j=0}^r\binom{m-1-j}{r-j}e_{2j}.
\end{equation}
Indeed $m-r\ge1$, so the negative binomial expansion gives the coefficient on the right. The multiplier reduces the total exponent of the two factors $1\pm u$ to $2r$ on an ordinary row and to $2r-1$ at a branch. This is why one coefficient works in both cases.

\begin{lemma}\label{rows}
On a row of signs,
\[
 B_r\equiv(-1)^{m+r}\prod_b h_b\pmod{2^{2r+1}}.
\]
On the row at a branch $b$, one has the integer identity
\[
 B_r=4^r\binom{k_b+r}{2r}.
\]
\end{lemma}
\begin{proof}
Reverse signs if necessary so that the number $d$ of negative entries is at least the number of positive ones. Let $\delta$ count zero entries, so $\delta=0$ or $1$ and $d\ge m$. Put $D=d+r-m$ and $N=2r-\delta$. In formal power series \eqref{B} becomes
\begin{align*}
 B_r
 &= [u^{2r}](1-u)^D(1+u)^{N-D}\\
 &= [u^{2r}]\sum_{j=0}^{D}(-2)^j\binom Dj u^j(1+u)^{N-j}.
\end{align*}
The second line follows by writing $(1-u)/(1+u)=1-2u/(1+u)$. This is the binary Krawtchouk generating expression on the usual grid \cite[(18.23.3)]{DLMF}. The displayed expansion works also for $D>N$. The evaluation in degree $N+1$ below is the falling-factorial identity of \cite[(1), (8)--(9)]{MTV} after multiplying their monic polynomial by $(-2)^{N+1}/(N+1)!$ at parameter $1/2$.

If $\delta=0$, each $j\le2r$ contributes $(-2)^j\binom Dj$. Completing the sum to $(1-2)^D$ changes it by a multiple of $2^{2r+1}$. Thus $B_r\equiv(-1)^D=(-1)^{m+r}\prod_b h_b$ modulo this power. If $\delta=1$, the terms $j<2r$ have degree at most $2r-1$, and $j>2r$ cannot contribute. Now $d=m+k_b$. The term at $j=2r$ gives $4^r\binom{k_b+r}{2r}$, including the case $D<2r$ when it is absent.
\end{proof}

\begin{proof}[Proof of the theorem]
The fibre over $x$ has $1+\chi(c)\prod_b h_b$ points, and similarly for each subproduct. Thus
\[
 \sum_x e_{2j}=-A_j\quad(j\ge1),\qquad
 \sum_x\prod_b h_b=-\chi(c)a(C).
\]
In particular $A_1=0$ since any two distinct forms are coordinates in which the character sum becomes $\sum_{u\in\F_q}\chi(u)$. Sum \eqref{B} over the projective line and use Lemma~\ref{rows}. This gives
\[
 \binom gr(q+1)-\sum_{j=2}^r\binom{g-j}{r-j}A_j
 \equiv-(-1)^{m+r}\chi(c)a(C)+4^r\bit_r\pmod{2^{2r+1}}.
\]
Solving for $a(C)$ proves \eqref{master}. Taking $r=2$ proves \eqref{elliptic}.
\end{proof}

\paragraph{What the weights add.}
For $r=2$ the row expression is $e_4+(m-2)e_2+\binom{m-1}{2}$. The $e_2$ term disappears after summation. At $r=g$ all the trace weights are one. Indeed $\sum_j e_{2j}$ is half the sum of $\prod_b(1+h_b)$ and $\prod_b(1-h_b)$. On ordinary rows this is zero or $2^{2g+1}$, and at a branch it is $2^{2g}$ precisely when all remaining signs agree, zero otherwise. Separating the full product gives the endpoint. Thus for consecutive monic roots with infinity the endpoint is already implicit in the all-square word expansion \cite[(25)--(32)]{BT}, with the infinity row and root corrections included.

The qualitative subset bound has a direct explanation. Off the branches choose one label $*$ and put $v_i=(1-h_i h_*)/2$ for $i\ne *$. The full product equals $\prod_{i\ne *}(1-2v_i)$. Modulo $2^{2r+1}$ only intersections of at most $2r$ columns matter. Expanding each such intersection in signs uses even subsets of size at most $2r$, since an odd subset acquires the label $*$. The removed rows are known from branch signs. Formula~\eqref{master} gives a symmetric sum with no distinguished label and compresses the branch contribution to one bit. For $1<r<g$ the auxiliary genera stay at most $r-1$ even as $g$ increases.

\section{Exact residue tables and the next digit}\label{sec:tables}

Let $n=2g+1$ or $2g+2$ and use standard forms. For odd $n$ we include the extra branch at infinity. Put $[n]=\{1,\dots,n\}$ and define
\[
 M_I=\sum_{x\in\F_q}\prod_{i\in I}\chi(x-a_i),\qquad
 N_I^-=N_I((-1)_{i\in I}),\qquad N_\varnothing^-=q .
\]
For $I\ne\varnothing$ the trace of the monic subproduct on $I$ is
\begin{equation}\label{moment}
 a(C_{A_I})=-M_I-\ind_{2\mid |I|}.
\end{equation}

\begin{lemma}\label{inversion}
For $s\ge2$, the information in $\D_s$ is equivalent, at fixed $q,n$, to the pair signs $\chi(a_i-a_j)$ for $i\ne j$ and the traces \eqref{moment} for $3\le |I|\le s$.
\end{lemma}
\begin{proof}
A pair cell with one specified zero determines the other sign. Weighting each cell by $\prod_{i\in I}\sigma_i$ gives $M_I$. Conversely, $M_\varnothing=q$, single moments vanish and pair moments equal $-1$. Indeed on $x\ne a_j$ the substitution $(x-a_i)/(x-a_j)$ runs through $\F_q\setminus\{1\}$, and the omitted row contributes zero.

Fix $I$ and write $h_i(x)=\chi(x-a_i)$. Each cell with a zero is determined by the rows $x=a_i$, $i\in I$, hence by the pair signs. For $J\subseteq I$ subtract these same rows from \emph{every} moment, putting
\[
 M^I_J=M_J-\sum_{i\in I}\prod_{j\in J} h_j(a_i).
\]
In particular $M^I_\varnothing=q-|I|$. For $\sigma\in\{\pm1\}^I$, expand the product of the sign indicators on the remaining rows to obtain
\[
 N_I(\sigma)=2^{-|I|}\sum_{J\subseteq I}M^I_J\prod_{j\in J}\sigma_j .
\]
This accounts for every cell.
\end{proof}

Write $\Delta$ for the value on a first tuple minus that on a second. The following observation reduces loss of a digit to one parity test.

\begin{prop}\label{next}
For $2\le s<n$, equality of $\D_s$ implies
\begin{equation}\label{parity}
 \Delta a(C_A)\equiv 2^{s+1}
          \sum_{|I|=s+1}\Delta N_I^- \pmod{2^{s+2}} .
\end{equation}
In particular $\D_s$ determines the trace modulo $2^{s+1}$. If the two traces are unequal modulo $2^{s+2}$, then some restriction to $s+1$ labels is itself a witness to this failure.
\end{prop}
\begin{proof}
Replace a zero in the character at any root by $+1$. The modified entry is $1-2\ind_{\chi(x-a_i)=-1}$. Expanding the product and restoring the root rows gives
\begin{equation}\label{affine}
 a(C_A)=-\sum_{I\subseteq[n]}(-2)^{|I|}N_I^-
    +\sum_{i=1}^n\prod_{j\ne i}\chi(a_i-a_j)-\ind_{2\mid n}.
\end{equation}
All terms through size $s$ and all root corrections cancel in the difference. The sign on $2^{s+1}$ is immaterial modulo $2^{s+2}$. An odd sum has at least one odd summand, to which the same argument applies on the restricted tuple.
\end{proof}

For even $s=2r\le 2g$, Theorem~\ref{general} needs just a weighted sum of traces and one parity correction. In particular, $\D_4$ gives all the elliptic traces as integers, while \eqref{elliptic} uses only their residues. Does the extra information in the tables supply a further digit?

\section{Three sharp thresholds in genus three}\label{sec:sharp}

\begin{theorem}\label{examples}
For each $s\in\{3,4,5\}$ there exist two monic split genus-three curves over the same odd finite field with equal $\D_s$ but unequal traces modulo $2^{s+2}$. For $s=3$ exactly 69 of the 70 corresponding elliptic traces can agree modulo 32.
\end{theorem}

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$s$ & $q$ & Equal cells & $a(C_A)$ & $a(C_{A'})$ & First failing modulus\\
\midrule
3 & 233   & 1,155 & 10 & 26 & 32\\
4 & 6,561 & 3,990 & $-86$ & 74 & 64\\
5 & 1,009 & 9,093 & $-14$ & 50 & 128\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
We give finite certificates. In each case a direct check is as follows. Make a list $L$ on the field with $L(0)=0$, $L(u^2)=1$ for every nonzero $u$ and $L=-1$ elsewhere. For each $x$ form the seven entries $L(x-a_i)$. For a subset $I$, tally their restrictions to $I$ and compare each bin with the corresponding bin for the other tuple. Missing bins have count zero. The number of cells compared through level $s$ is $\sum_{j=1}^s\binom7j3^j$. The full trace is minus the sum over the field of the products of the seven entries. The ancillary program \texttt{verify.py} uses the same counting rule. It obtains the character by Euler's criterion over prime fields and by a full multiplicative cycle over the two extension fields. It forms all smaller tables by summing cells of the full table.

\paragraph{Three roots.}
Over $\F_{233}$ use
\[
 A_t=(2,11,38,133,150,220,t),\quad t=0,1 .
\]
The two tuples agree in all cells through triples. Even the 29th powers of corresponding pair differences agree. For the six fixed roots $b$ the two lists of $(b-t)^{29}$ are both $(1,12,1,89,136,144)$.
The branch sums \eqref{bit} in the displayed order followed by infinity are
\[
 (7,-3,3,-1,-1,1,3,7).
\]
Thus $\bit_2=0$. The two rows below evaluate \eqref{elliptic}. The elliptic sums are separated according to the presence of infinity.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$t$ & With $\infty$ & Finite only & $A_2-3(233+1)$ & $a(C_{A_t})$\\
\midrule
0&50&$-42$&$-694$&10\\
1&50&6&$-646$&26\\
\bottomrule
\end{tabular}
\end{center}
Among the 35 finite quadruples, ten traces change. Nine change by $\pm32$. For $\{11,38,220,t\}$ the trace changes from 22 to $-26$ and the simultaneous nonsquare count from 11 to 14. The change $-48\equiv16\pmod{32}$ accounts for the full change modulo 32.

\paragraph{Four roots.}
Represent $\F_{6561}$ by $\F_3[z]/(z^8-z^3-1)$, with a label $\sum_{j=0}^7 b_j3^j$ denoting $\sum b_j z^j$ for $0\le b_j<3$. The powers $1,z,\ldots,z^{6559}$ exhaust the nonzero tuples and $z^{6560}=1$ by direct enumeration. This also certifies the field model. In this notation use
\[
 \begin{aligned}
 A &=(0,1,36,1345,5372,655,1606),\\
 A'&=(0,1,1818,156,1444,1945,2150).
 \end{aligned}
\]
All 3,990 cells through four roots agree. In the following table a string of digits indicates the subset of the corresponding labels. These are all changes of $N_I^-$ for $|I|=5$.
\begin{center}
\small
\begin{tabular}{lrrrrrrr}
\toprule
$I$ &12345&12347&12356&12357&13457&13467&13567\\
\midrule
$A$&227&209&210&201&209&200&201\\
$A'$&231&200&212&204&200&209&200\\
\bottomrule
\end{tabular}
\end{center}
Five differences are odd. The full traces $-86$ and $74$ differ by $-160$, which is 32 modulo 64. All 70 elliptic traces agree as integers by Lemma~\ref{inversion}.

\paragraph{Five roots.}
Over $\F_{1009}$ use
\[
 A=(309,844,143,308,148,474,0),\qquad
 A'=(849,166,5,848,148,683,0).
\]
The corresponding pair differences have equal twelfth powers, and all cells through five roots agree. For $I=[7]\setminus\{i\}$ the six-root calculations are
\begin{center}
\begin{tabular}{crrrr}
\toprule
Omitted $i$ & $a(C_{A_I})$ & $a(C_{A'_I})$ & $N_I^-(A)$ & $N_I^-(A')$\\
\midrule
1 & $-8$ & $-8$ &9 &9\\
2 &8 &8 &16 &16\\
3 &0 &0 &16 &16\\
4 &56 &56 &9 &9\\
5 &$-84$ &$-84$ &18 &18\\
6 &0 &$-64$ &15 &16\\
7 &$-8$ &$-8$ &13 &13\\
\bottomrule
\end{tabular}
\end{center}
Only the table omitting label 6 changes. All its 64 cells without zeros change by one in absolute value, as follows also by the inversion in Lemma~\ref{inversion}. The full point counts are 1,024 and 960, giving the asserted traces.
\end{proof}

The same limitation at $s=4$ already occurs in genus two over a prime field. Take $(15,29,69,135,t)$ for $t=0,1$ over $\F_{149}$. The 780 cells through four roots agree. The numbers of simultaneous nonsquares on all five roots are 5 and 4. The full traces are 24 and $-8$, respectively.

\section{Why triples fail in every genus above one}\label{sec:family}

\begin{theorem}\label{family}
For every $g\ge2$, infinitely many finite fields of characteristic five admit two monic split curves of genus $g$ whose finite root tuples differ in one coordinate, with identical $\D_3$ and traces differing by 16 modulo 32.
\end{theorem}
\begin{proof}
Take a positive integer $d\equiv1\pmod4$, $P=5^d\ge2g+1$, $K=\F_{P^4}$ and $\sigma(x)=x^P$. Choose $z$ in an algebraic closure of $\F_5$ with $z^4=3$. The element $z$ has degree four over $\F_5$ since $z^5=3z$ and 3 has order four in $\F_5^\times$. Thus $z\in\F_{625}\subseteq K$ and, since $d\equiv1\pmod4$, $\sigma(z)=3z$ and $\sigma(z^3)=2z^3$. Consider
\[
 R=\{3+az:a\in\F_P^\times\},\qquad
 S=\{3+az^3:a\in\F_P^\times\}.
\]
They are disjoint and avoid $\F_P$, by the two distinct eigenvalues. Our finite roots will be $t,2,u$ with $u=3+z^3\in S$, and $2g-2$ distinct elements of $R$. Compare $t=0$ with $t=1$.

The following maps of the field have the form $x\mapsto c_0+c_1\sigma^j(x)$ with $c_1\in\F_5^\times$. They preserve difference characters since $\sigma$ preserves squares and $\F_5^\times$ consists of squares in $K$. First consider any triple involving $t$ and omitting 2. The map $x\mapsto 1-\sigma^2(x)$ exchanges the moving positions and fixes $R\cup S$ pointwise. This also handles the pair signs, except for the pair $t,2$, where both differences are nonzero elements of $\F_5$. For a triple $(0,2,b)$ with $b\in R$, the map $x\mapsto 2+2\sigma(x)$ takes it to $(2,1,b)$. For $b\in S$ use $x\mapsto 2+2\sigma^3(x)$. These maps preserve the product moment. Lemma~\ref{inversion} now gives equality of the labelled tables through triples, despite the permutation of two positions in the last calculation.

The only possible changes of four-branch traces are therefore on $\{t,2,b,u\}$ with $b\in R$. Indeed the map using $\sigma$ also works with two elements of $R$, and all sets containing infinity correspond to triples. Let $e_t(b)$ denote the trace on this quadruple. By Proposition~\ref{next}, $16\mid e_0(b)-e_1(b)$. In $\F_5[z]/(z^4-3)$, direct evaluation of $-1-\sum_x\chi((x-t)(x-2)(x-b)(x-u))$ gives
\[
 \begin{array}{c|rr}
 b & e_0(b)&e_1(b)\\ \hline
 3+z & -2 &46\\
 3+2z & -2 &-2
 \end{array}
\]
These positions retain opposite values of $(e_0-e_1)/16$ modulo two in $K$. Indeed $[K:\F_{625}]=d$. If an elliptic curve over $\F_Q$ has trace $v$, its trace in degree $j$ is the sum of the $j$th powers of the roots of $X^2-vX+Q$ \cite[\S3.3]{Harvey}. Hence
\[
 L_0=2,\qquad L_1=v,\qquad L_j=vL_{j-1}-Q L_{j-2}\quad(j\ge2).
\]
For odd $d$ the polynomial $L_d$ is odd with linear coefficient $d(-Q)^{(d-1)/2}$, by the recurrence and $L_{2i}(0)=2(-Q)^i$. At even $v$ its derivative is odd. For $Q=625$ and $16\mid h$, expansion in $h$ gives $L_d(v+h)-L_d(v)\equiv hL'_d(v)\equiv h\pmod{32}$.

Include the two displayed positions. Group the remaining $P-3$ elements of $R$ by the parity of $(e_0-e_1)/16$. Pair within each class, discarding at most two elements altogether. This gives at least $(P-5)/2\ge g-2$ pairs. Choosing any $g-2$ of them gives the required $2g-2$ positions, with an odd total of the parities. The branch signs agree, so \eqref{elliptic} gives the claimed difference.
\end{proof}

The fields here have characteristic five. This proves a failure of uniform determination across odd finite fields. The existence of prime fields with the same property in every genus is a separate question.
\subsection{The first missing digit over extensions}
\begin{corollary}\label{odd}
Suppose $s\in\{2,3,4\}$, $s<n$, and $\D_s(A)=\D_s(A')$ over $\F_q$. The tables remain equal over $\F_{q^d}$ for every $d\ge1$. For the full trace difference $\Delta a_d$ in degree $d$,
\[
 \Delta a_d\equiv d\,\Delta a_1\pmod{2^{s+2}} .
\]
In particular the failures in Theorem~\ref{examples} for $s=3,4$ persist in every odd degree.
\end{corollary}
\begin{proof}
Pair signs become their $d$th powers, and the only other traces needed in Lemma~\ref{inversion} are elliptic. The recurrence above therefore gives table equality. Put $h=2^{s+1}$. Applying \eqref{parity} to the full tuples and to every restriction of size $s+1$ gives
\[
 \Delta a_d\equiv\sum_{|I|=s+1}\Delta a_{I,d}\pmod{2h}.
\]
It suffices to work on one restriction. For even $d$ its all-nonsquare count on either side is even. Indeed the nontrivial automorphism over $\F_{q^{d/2}}$ pairs the rows, and all nonzero elements of that subfield are squares in $\F_{q^d}$. Apply \eqref{parity}. For $s=2,3$ the restriction has genus one. Its traces are even since it has an even number of rational branches and all other rational fibres have size zero or two. For odd $d$ the recurrence argument above works with $h$ in place of 16.

For $s=4$ each restriction has genus two and $h=32$. Write $a=a_{I,1}$ and use the zeta numerator
\[
 P=1-aT+bT^2-qaT^3+q^2T^4,\qquad
 -TP'/P=\sum_{d\ge1}a_{I,d}T^d
\]
as in \cite[(3.3.1), Theorem~3.3.2]{Harvey}, with the prime denoting differentiation. We have $P\equiv(1+T)^4\pmod2$ by \cite[Proposition~2.4]{Costa}. As $h\mid\Delta a$ and $2h\mid\Delta a_{I,2}$, the identity $a_{I,2}=a^2-2b$ and evenness of both traces $a$ give $h\mid\Delta b$. Thus $P_A/P_{A'}=1+hU$ for an integral formal power series $U$. Modulo two, putting $e=\Delta a/h$ and $f=\Delta b/h$, we find
\[
 U\equiv\frac{e(T+T^3)+fT^2}{(1+T)^4},\qquad
 \sum_{d\ge1}\frac{\Delta a_{I,d}}h T^d
 =\frac{-TU'}{1+hU}\equiv e\frac{T}{(1+T)^2}.
\]
The coefficient of $T^d$ in the last series is $de$ modulo two. This proves the claim.
\end{proof}

\paragraph{Failure of persistence at five.}
In the $\F_{1009}$ example the five labels $I=\{2,4,5,6,7\}$ have $a=-8$ on both sides. In degree two the traces are $1604$ and $-1212$. To check these integers, use the nonsquare $11$ and evaluate
\[
 -\sum_{x,y\in\F_{1009}}\prod_{i\in I}\chi\big((x-a_i)^2-11y^2\big).
\]
This is \eqref{moment} in the quadratic extension, since its quadratic character is the base character of the norm and the degree of the subproduct is odd. Thus $b=-770$ and $b=638$, respectively. In degree three the formula $a_{I,3}=a^3-3ab+3qa$ gives a trace difference of $-33\,792$. By Lemma~\ref{inversion} the two $\D_5$ are then unequal.

\section{An extra digit from symmetry}\label{sec:symmetry}

The examples above have no obligation to respect a common symmetry of the labels. A symmetry can force the sum in \eqref{parity} to vanish modulo two. We give two versions. For the first, the symmetry must preserve the affine chart. The second allows it to move the point at infinity.

\begin{theorem}\label{sym}
Suppose $A,A'$ have identical $\D_s$, with $2\le s<n$. Each of the following conditions implies
\[
 a(C_A)\equiv a(C_{A'})\pmod{2^{s+2}} .
\]
\begin{enumerate}
 \item On each tuple there is a reflection $x\mapsto b-x$ inducing the same permutation of the finite labels. The two constants $b$ may differ.
 \item $s=2r\ge4$ and a nonidentity projective involution with two rational fixed points acts on each projective branch set, inducing the same permutation of all branch labels. The two projective involutions may differ.
\end{enumerate}
When $s=2g$ and $g\ge2$, condition 2 allows odd-degree models provided the split involutions induce the same permutation on the finite labels together with infinity.
\end{theorem}

\begin{proof}[Proof under condition 1]
Put $k=s+1$ and write $\pi$ for the common permutation. For a $k$-set $I$ of finite labels let $m_I(w)$ count the rows on $I$ with sign vector $w\in\{\pm1\}^{I}$. On either tuple the $k$ rows having a zero in $I$ are determined by the pair signs and agree on the two sides. After removing them, every moment of degree below $k$ agrees. Expanding the sign indicator as in Lemma~\ref{inversion} gives
\begin{equation}\label{signaff}
 \Delta m_I(w)=2^{-k}\Delta M_I\prod_{i\in I}w_i.
\end{equation}
In particular, all sign cells for $I$ have the same difference modulo two.

The reflection takes the signs on $I$ to those on $\pi I$ by permuting coordinates and multiplying by $\chi(-1)$. Consequently two distinct $k$-sets exchanged by $\pi$ cancel modulo two in \eqref{parity}. Consider an invariant $I$. It has at most one fixed label and all other labels are transposed in pairs. If there is a fixed label and $\chi(-1)=-1$, the reflection reverses the full sign product on this odd-sized set, so $M_I=0$ on each side.

Otherwise the action on sign vectors has at least four fixed vectors. Each transposition permits two choices and a fixed label, if present, also permits two. Here $k\ge3$. At most two of these vectors can be attained at a fixed field element of either reflection, since each reflection has one affine fixed point. Choose another fixed vector. The rows giving it occur in pairs on both sides and both counts are even. By \eqref{signaff}, $\Delta N_I^-$ is even. This proves the assertion by \eqref{parity}.
\end{proof}

\begin{proof}[Proof under condition 2]
Put $k=2r+2$. By Lemma~\ref{inversion} all traces on even projective subsets of size at most $k-2$ agree. For a subset containing infinity apply \eqref{moment} to its finite labels. All branch rows also agree, using standard forms with representatives $(a_i,1)^t$ and $(1,0)^t$. For $r<g$ apply \eqref{master} with $r+1$. The lower terms cancel and the coefficient of $A_{r+1}$ inside the parentheses is one. Reducing from $2^{k+1}$ to $2^k$, it suffices to show
\begin{equation}\label{required}
 \sum_{|J|=k}\Delta a_J\equiv0\pmod{2^k}.
\end{equation}
For $r=g$ the sum consists of the full trace difference, so \eqref{required} is also the desired statement in that case.

For each $J$ record the signs of the forms at points of $\PP^1(\F_q)\setminus J$, using any representative of each point. Their classes lie in
\[
 W_J=\{\pm1\}^J/\{\text{simultaneous reversal}\}.
\]
Its characters are products on even subsets. Let $m_J(w)$ count points in a class $w$. All proper even moments on these points agree, since the contributions at the removed branches are determined by the pair signs. The full moment difference is $-\Delta a_J$. Character inversion therefore gives
\begin{equation}\label{signproj}
 \Delta m_J(w)=-2^{1-k}\Delta a_J\prod_{j\in J}w_j .
\end{equation}
This proves divisibility by $2^{k-1}$ and reduces the next digit to the parity of any one class difference.

We check that the class actions on the two configurations agree. Write $v_i=(a_i,1)^t$ for finite labels and $v_\infty=(1,0)^t$ if needed. In the standard convention $\ell_i(v)=d_i\det(v,v_i)$ with $d_i=1$ for finite labels and $d_\infty=-1$.

Choose a matrix $M$ for each involution with $M^2=I_2$ and $\det M=-1$. This is possible since the two eigendirections are rational and the ratio of eigenvalues is $-1$. Write $Mv_i=\alpha_i v_{\pi i}$. For distinct labels,
\[
 \chi(\alpha_i\alpha_j)=
 \chi\!\left(\frac{-\det(v_i,v_j)}{\det(v_{\pi i},v_{\pi j})}\right).
\]
The right side is common to the two tuples, including pairs involving infinity. Hence the two lists of $\chi(\alpha_i)$ agree up to a simultaneous reversal. The exact transformation is
\[
 \ell_{\pi i}(Mv)=-\frac{d_{\pi i}}{\alpha_i d_i}\ell_i(v).
\]
The multiplier characters therefore give the same signed permutation modulo simultaneous reversal, even when the involution moves infinity.

For exchanged subsets $J,\pi J$, the quotients $\Delta a_J/2^{k-1}$ and $\Delta a_{\pi J}/2^{k-1}$ have the same parity by \eqref{signproj}. For an invariant $J$, there are zero or two fixed labels. Each transposition has sign product $+1$ by $M^2=I_2$. If the two fixed labels have different multiplier characters the full product reverses, forcing both traces on $J$ to vanish. Otherwise there are $2^{k/2}$ fixed classes. With no fixed labels a representative can be sent to itself or its negative, with one free sign per transposition before division by simultaneous reversal. With two fixed labels the sign of this common multiplier is prescribed, but the two singleton signs can be chosen freely. The counts are respectively $2\cdot 2^{k/2}/2$ and $4\cdot 2^{(k-2)/2}/2$.

As $k\ge6$, more than four classes are fixed. At most four classes can be attained at rational fixed points of the two involutions combined. In a remaining fixed class both counts are even. Equation~\eqref{signproj} gives $2^k\mid\Delta a_J$ on each invariant $J$. The paired subsets now give \eqref{required}, as desired.
\end{proof}

In genus three, two monic septics with equal $\D_6$ and a common split involution on the eight branch labels thus have equal traces modulo 256. The fixed-class argument uses the rational eigendirections. A projective involution without rational fixed points can have a matrix whose square is a nonsquare scalar, in which case the sign product on each transposition is $-1$.
\paragraph{Why the projective assertion starts at four.}
For $t=4,5$ take $(0,1,t)$ over $\F_{11}$. Both $t$ and $t-1$ are squares in each case, so the pair signs and hence $\D_2$ agree. Each split involution $x\mapsto t/x$ exchanges $0$ with infinity and $1$ with $t$. Yet the two cubic traces are $-4$ and $4$ by direct summation. They differ modulo 16. The four fixed classes possible at $k=4$ no longer suffice for the argument.
\begin{prop}\label{reflectsharp}
For each $s=2,3,4$ the gain of one digit under affine reflection in Theorem~\ref{sym} is best possible.
\end{prop}
\begin{proof}
Use the reflection $x\mapsto-x$. Let $U_t=(1,-1,t,-t)$ for $s=2$ and $U_t=(0,1,-1,t,-t)$ for $s=3,4$. Direct summation as in Theorem~\ref{examples} yields
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$s$ & $q$ & $t$ & $t'$ & Equal cells through $s$ & $a(C_{U_t})$ & $a(C_{U_{t'}})$\\
\midrule
2 & 23  & 3   & 2  & 66 & $-8$ & 8\\
3 & 233 & 31  & 14 & 375 & $-44$ & $-12$\\
4 & 313 & 116 & 98 & 780 & $-44$ & 20\\
\bottomrule
\end{tabular}
\end{center}
In each row the number of matching cells is $\sum_{j=1}^s3^j\binom{n}{j}$, and the trace difference is $-2^{s+2}$. Thus equal inputs can give distinct residues modulo $2^{s+3}$.
\end{proof}

\section{The remaining digit}

\begin{question}
If two labelled seven-tuples over the same odd finite field have identical $\D_6$, must their genus-three traces agree modulo 256?
\end{question}

The data in this question consist equivalently of 21 pair signs in fixed orientations, 70 elliptic traces and 28 genus-two traces. Proposition~\ref{next} reduces the question to the parity of the difference between two counts of simultaneous nonsquares on all seven labels. A negative answer in any genus for the implication from $\D_6$ to the trace modulo 256 would already give a negative answer on seven labels. Theorem~\ref{sym} gives an affirmative answer under the common split involution hypothesis. We leave the unrestricted question unanswered.

The precise task is small enough to state without curves. Form two arrays of seven character columns over the same odd field. If every projection obtained by dropping one column has the same multiset of rows in both arrays, can the number of rows $(-1,-1,-1,-1,-1,-1,-1)$ differ by an odd integer? After removing the common root rows and cancelling matching sign rows, encode a row by its set of negative positions. Equality of the proper projections then gives a $[6]$-trade, allowing repeated blocks, in the terminology of \cite[\S1]{Trade}. The character-column condition is essential. Unrestricted arrays can simply use the two complementary sets of sign vectors of prescribed product, giving the same proper projections and opposite parities.

\paragraph{Reproducibility.}
The file \texttt{verify.py} runs with Python 3.10 or later, with assertions enabled and no external packages. It verifies the finite certificates in Sections~\ref{sec:sharp}, \ref{sec:family} and~\ref{sec:symmetry} and checks \eqref{master} on every even branch set of size at least four over $\F_p$ for $p=3,5,7,11,13$. Each set is checked at every admissible level with the standard forms and again with a nonsquare scaling on labels divisible by three (numbering infinity by $p$), compensating by a global twist. This gives 20,394 cases counting sign conventions, and 49,450 congruence checks. These last checks supplement the proof. None of the existence results depends on the completeness of a search for examples.

\paragraph{Acknowledgement.}
OpenAI language models assisted with mathematical arguments, the construction and verification of examples, the literature search and drafting.

\end{document}